\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[T1]{fontenc}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks
\newcommand{\C}{\mathbb C}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ord}{\operatorname{ord}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\title{Primitive norm degrees in a power basis after polynomial substitution}
\author{Pengcheng Chen}\date{29 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study norm degrees in a monogenic polynomial order after a
polynomial substitution. We take primitive coordinate vectors
outside the lower order and vary the number of allowed powers of
the generator. For a monic irreducible polynomial split into
Laurent factors at infinity, a finite linear test for each vector
of branch degrees depends on the substitution only through its
degree. For one plus a product of distinct linear factors with
polynomial centers, at least one difference being nonconstant,
we determine the full-basis minimum and its equality classes.
Omitting the highest power preserves the set of norm degrees,
although the sets of branch vectors can grow strictly at every
step. With one moving center we compute the full spectrum and
construct arbitrarily long strict chains of norm-degree spectra.
For quadratic substitution we determine the first layer giving the
full spectrum for algebraically independent constant centers and
exhibit real configurations that reach it earlier.
\end{abstract}

\section{The question and the results}
Let $a_1,\ldots,a_d\in\C[S]$ be distinct, $d\ge3$, with at least
one nonconstant difference. Put
\[
 f(S,X)=1+\prod_{i=1}^d(X-a_i(S)),\qquad f(S,\beta)=0,\qquad
 S=P(T),\quad P\in\C[T],\quad m=\deg P\ge2 .
\]
For $2\le\ell\le d$ consider
\[
 u=\sum_{j=0}^{\ell-1}p_j(T)\beta^j,\qquad
 \gcd(p_0,\ldots,p_{\ell-1})=1,\qquad
 (p_0,\ldots,p_{\ell-1})\notin\C[P]^\ell .
\]
Call these elements primitive and new. Write $\mathcal N_\ell$
for the set of degrees in $T$ of their norms to $\C(T)$.
We ask when the inclusions
\[
 \mathcal N_2\subseteq\mathcal N_3\subseteq\cdots\subseteq\mathcal N_d
\]
are strict. For example, with centers $0,1,2,3,S$ and $S=T^2$,
the first two layers have the same minimum six, but eight occurs
only after allowing a quadratic term. The element
$T+\beta(\beta-T^2)$ realizes it.

Theorem~\ref{last} proves that $\mathcal N_{d-1}=\mathcal N_d$
for every such configuration. This is equality of sets of integers.
In the one-moving-center family the branch vectors grow strictly at
every step, even the last (Proposition~\ref{strictvectors}).
Corollary~\ref{long} gives $k$ consecutive strict inclusions of
integer spectra starting at the binary layer, for any $k$.
With $d-1$ constant centers and $S$, the
whole spectrum in the full basis has an interval formula
(Theorem~\ref{rational}). When $m=2$ and the constants are
algebraically independent, the least $\ell$ giving the full
spectrum is $1+\lceil(d-1)/3\rceil$ (Theorem~\ref{star}).
For $d=14$ this index can drop from six to five while every
degree of a center difference stays unchanged
(Proposition~\ref{exceptional}).

The proof separates three issues. Theorem~\ref{vector} tests
a specified vector of degrees, allowing an arbitrary monic
irreducible polynomial split at infinity. Theorems~\ref{min}
and \ref{apery} concern the first value and the finite determination
of the full spectrum. The proof of Theorem~\ref{last} then uses
legal chip-firing moves, whereas the proof of Theorem~\ref{star}
uses factorization on a rational curve.

\paragraph{Related work.}
Norm form equations on modules are classical. Mason \cite{Mason}
and Ga\'al \cite[\S3, Corollary 1]{Gaal} give height bounds in
the nondegenerate setting. For a fixed degree of a polynomial
right side such bounds can already lead to finite searches by
interpolation and elimination. The full module here contains
infinite unit orbits. In the binary setting Ziegler \cite{Zi}
treats the cubic problem, and Fuchs, Jurasi\'c and Paulin
\cite[Theorem 1.1 and the following paragraph]{FJP} record
descent of the solutions in a quartic family. Fuchs and
Jadrijevi\'c \cite[Theorem 1]{FJ} classify solutions up to a
degree bound for another quartic family. In the split-center setting,
Chen \cite[Lemma 2.1, proof of Lemma 2.2 and Proposition 2.3]{Chen}
gives the local expansions, an interpolation argument and a unit
basis of the polynomial order. We use these methods in the generality
of that section. No strict ordering of center degrees is needed.

Simultaneous pole orders on the normal curve belong to the
theory of generalized Weierstrass semigroups \cite{Delgado,MW}.
For invariant divisors on Kummer covers, Maharaj's decomposition
\cite[Theorem 2.2]{Mah} separates powers of a generator.
See \cite[Theorem 2.2]{Kum} for a single cover. Floor tests at
totally ramified points, including the extension to signed vectors,
appear in \cite[Theorem 2.6 and the subsequent discussion]{CMT}.
Here a general polynomial substitution need not give a cyclic
cover. We work in the original order. For each allowed prefix of
the basis we must also avoid a common coordinate zero on every
finite fiber and exclude the lower order.

\paragraph{Relation to the earlier calculations.}
The working manuscript \emph{Two restrictions on new elements
after polynomial substitution} already treats the column test,
the minimum, finite determination in the full basis and a binary
gap. The present comparison concerns in particular the last power,
long chains, and the dependence of intermediate layers on the centers.
Earlier notes on two coefficient columns, sharp degree thresholds,
primitive minima and small norms in split orders underlie the
reductions below.

The companion manuscript \emph{The degree spectrum of primitive
values after polynomial substitution} gives an explicit binary
criterion, the reduced component geometry and uniform truncations
of continued fractions. Its vector existence question is exactly
our two-coordinate case. We identify the common linear space
below. We do not infer a uniform truncation or a component
classification for general layers from the vector test.
All arguments needed here are included.

\section{Columns of a substitution}
Let $f(S,X)$ be monic irreducible of degree $d\ge3$ in $X$ over
$\C[S]$, with all roots $\beta_i$ in $\C((1/S))$. Put $S=P(T)$ with $P\in\C[T]$
of degree $m\ge2$, and write
\[
 K_0=\C(S,\beta),\quad K=K_0(T),\quad
 A_0=\C[S,\beta],\quad A=\C[T,\beta],\qquad f(S,\beta)=0 .
\]
There are $d$ infinite places of $K_0$, one per Laurent root,
each with $\ord S=-1$. At an extension of any one of them with
ramification index $e$ we have $-e=m\ord T$. Thus $m\mid e$,
and $e\le[K:K_0]\le m$ gives total ramification and $[K:K_0]=m$.
As $[\C(T):\C(S)]=m$, we get $[K:\C(T)]=d$ and linear
disjointness of $\C(T)$ and $K_0$ over $\C(S)$.
Write $v_i$ for the highest Laurent exponent in the relevant parameter,
$\deg 0=-\infty$, and $N_0,N$ for degrees of norms to the respective
parameter fields. For $0\ne u\in A$ we have
\[
 u=\sum_{h=0}^{m-1}T^hu_h,\quad u_h\in A_0,\qquad
 v_i(u)=\max_h\{m v_i(u_h)+h\},\quad N(u)=\sum_i v_i(u).
\]
Indeed $1,T,\ldots,T^{m-1}$ form a free basis over the lower ring and the finite entries
of the maximum are distinct modulo $m$. A primitive new element
has relatively prime coordinates in $1,\beta,\ldots,\beta^{d-1}$
over $\C[T]$ and lies outside $A_0$. Both conditions are invariant
under multiplication by an old order unit, whose inverse also acts
over $\C[S]$. Such multiplication need not preserve a proper
initial segment of the basis. Throughout, a unit means a unit
of the indicated order. A nonzero element of norm degree zero
is such a unit, since its multiplication matrix has determinant
in $\C^\times$ and the adjugate gives its inverse.

\begin{proposition}
$A^\times=A_0^\times$. Every primitive new element satisfies
$N(u)\ge m+d-1$.
\end{proposition}
\begin{proof}
For any nonzero column $N(u)\ge mN_0(u_h)+dh\ge dh$, proving
the unit assertion. For a primitive new element, if all columns lie on a single $\C(S)$-line,
a primitive polynomial vector over $\C[S]$ spanning it divides
out to leave scalar polynomial multipliers by B\'ezout. Primitivity
upstairs then makes their combined multiplier constant.
Thus two columns $u_j,u_k$ with $j>k$ are independent.
Put $H=\sum_i\max(v_i(u_j),v_i(u_k))$. If $H=0$, both norm
degrees are zero and the two vectors of degrees coincide. The ratio
is a unit with no pole anywhere on the complete normal curve, hence
constant. Thus $H\ge1$. At most $H$ indices have the second degree
strictly larger, by subtracting $N_0(u_j)$. Consequently
\[
 N(u)\ge mH+dj-(j-k)H\ge m+(d-1)j+k\ge m+d-1 .
\]
\end{proof}
The lower bound and the two-column argument already occur in
the earlier binary threshold calculations. Here the number of
coordinates is unrestricted.

\begin{theorem}[A test for a prescribed vector]\label{vector}
Restrict the representatives to the first $\ell$ powers
$\beta^j$ with $0\le j<\ell$, where $2\le\ell\le d$. For any
$b\in\Z^d$ set $r_i=b_i\bmod m$ in $[0,m-1]$ and define
\[
 V_h=\left\{F\in\C[S][X]_{<\ell}:
 v_i(F(\beta))\le\left\lfloor\frac{b_i-h}{m}\right\rfloor
 \text{ for all }i\right\},\qquad 0\le h<m .
\]
There is a primitive new element of degree vector $b$ in these
coordinates if and only if
\begin{enumerate}
\item $V_1\ne0$,
\item $\dim V_0-\dim V_m\ge2$, defining $V_m$ by the same bounds,
\item for each $i$ the bound at $i$ is attained by some member of
$V_{r_i}$.
\end{enumerate}
In particular the attainable vectors depend on $P$ only through
$m$. Dimensions here are over $\C$. Given exact arithmetic and
access to the labeled Laurent expansions, the tests use finite
linear algebra.
\end{theorem}
\begin{proof}
The column formula identifies the space satisfying the weak bounds
with $E=\bigoplus_{h=0}^{m-1} V_h$. These spaces are finite dimensional over $\C$.
Indeed interpolation at any $\ell$ roots bounds each polynomial
coefficient by the maximum, over the interpolation nodes, of the
evaluation bound plus the degree of the corresponding Lagrange
coefficient. For an explicit bound, add $\max(0,v_j(\beta))$ for
each numerator factor $X-\beta_j$ and subtract the degrees of the
denominator factors. Only finitely many Laurent coefficients are
then needed to enforce the bounds. A negative bound on a polynomial
coefficient sets it to zero. The spaces are nested in decreasing
order through $V_m$. At each $s\in\C$ evaluation of the polynomial coordinates
of $V_0$ at $s$ has kernel exactly $(S-s)V_m$, since division
lowers every finite degree by one. The rank is therefore constant,
equal to $\dim V_0-\dim V_m$. By the minor criterion this is also
the rank of its span over $\C(S)$. Necessity follows from the
presence of a positive column, the independent pair in the
preceding proof and the distinct residues.

For sufficiency, at each $t\in\C$ consider the linear map
\[
 E\longrightarrow\C^\ell,\qquad
 (F_h)_h\longmapsto\text{coefficient vector of }
                  \sum_h t^h F_h(P(t),X).
\]
The $h=0$ part already has rank at least two at every $t$.
The incidence set of pairs $(t,(F_h))$ giving zero has dimension
at most $1+\dim E-2$. Indeed, on each open set in the $t$-line
where a given two-rowed minor is nonzero we can solve for two
coordinates of $E$. These finitely many sets cover the line.
The closure of the projection of the incidence set to $E$ is proper.
Avoiding that closure ensures primitivity. The third test excludes
one proper hyperplane of cancellation at each vertex, and the first
lets us exclude the proper subspace with no positive columns.
All exclusions hold at once on a nonempty open subset of $E$.
\end{proof}
The third test is a drop in dimension when one bound is decreased
by one. When $A_0$ is normal and $\ell=d$, these spaces are the
usual spaces of functions with prescribed pole bounds at the
infinite points and no other poles. Compare the multipoint
dimension test in \cite[Proposition 2.1(1), preprint]{MW}. For a nonnormal order
or a restricted basis the definition of $V_h$ imposes additional
conditions. We ask for existence and leave the polynomial norm
itself unspecified.

\begin{example}[The three tests are independent]\label{indep}
Take centers $0,1,S$, in this order, and $\ell=3$.
The following rows fail just the indicated test. The dimensions
follow by the rational-function computation in
Theorem~\ref{rational}.
\[
\begin{array}{c|c|ccc|c}
m&b&\dim V_1&\dim V_0-\dim V_m&\text{all bounds attained}&
 \text{failed test}\\\hline
2&(0,0,2)&0&2&\text{yes}&1\\
2&(1,1,1)&1&1&\text{yes}&2\\
3&(1,1,5)&2&2&\text{no}&3
\end{array}
\]
In the first row $\beta+2$ is old. In the second row $T$ has
the desired degrees but has nonconstant content. In the third row
$V_2=0$ although the last branch requires residue two.
\end{example}

\paragraph{Comparison with the binary parameter space.}
For $\ell=2$ write a representative as $X-\beta Y$, with $X,Y$
polynomials in $T$. Put $\alpha_i=\beta_i(P)$,
$D=\max_{i\ne j}\deg_S(\beta_i-\beta_j)$, $e=\min b_i$,
$M=\max b_i$ and $H=M-mD$. Suppose $b$ is attainable, and
choose $i$ with $b_i=e$. Then
\[
 E=\{(X,Y):\deg Y\le H,\ \deg(X-\alpha_iY)\le e\},\qquad
 \sum_{h=0}^{m-1}\dim V_h=H+e+2 .
\]
Indeed there is a branch at distance degree $mD$ from $i$ by the
ultrametric inequality. Subtraction gives the bound on $Y$.
For an exact witness of denominator degree $L$ one has
$b_j=\max(e,L+\deg(\alpha_i-\alpha_j))$ for $j\ne i$,
including ties by minimality. Thus $M=\max(e,L+mD)$.
If $M>e$ we have $H=L$, and otherwise all bounds equal $e$.
This proves the reverse inclusion in both cases.

For the dimension formula take an exact witness $(X_0,Y_0)$.
Two independent columns with indices $j>k$ have nonzero polynomial
determinant over $\C[S]$. Subtracting $\beta_i$ times the denominator
row from the numerator row gives
\[
 0\le m\deg_S\det\le e+L-j-k ,
\]
so $H+e\ge L+e\ge1$. For $e\ge0$ the polynomial part of
$\alpha_iY$ permits $e+1$ free coefficients in $X$.
For $e<0$ it fixes $X$, and coefficients at
$T^{-u}$ for $1\le u\le-e-1$ of $\alpha_iY$ must vanish
(an empty list if $e=-1$). A dependence with weights $\lambda_u$
on these $-e-1$ rows gives a nonzero
$Q=\sum_{u=1}^{-e-1}\lambda_u T^{u-1}$.
Applying it to $Y=1,T,\ldots,T^H$ shows that the polynomial part
$R$ of $\alpha_iQ$ satisfies $\deg(R-\alpha_iQ)\le-H-2$.
Hence $RY_0-X_0Q$ has negative degree and is zero.
Coprimality forces $Y_0\mid Q$, impossible since
$\deg Q\le-e-2<L$. The rows are independent, proving the formula.

\section{The minimum in the full power basis}
From here on, as in the introduction, take
\[
 f=1+\prod_{i=1}^d(X-a_i),\qquad a_i\in\C[S]
\]
with distinct centers and at least one nonconstant difference.
Write $w_{ij}=\deg(a_i-a_j)$ off the diagonal, $w_{ii}=0$,
$s_i=\sum_jw_{ij}$ and $E_i=\{j:w_{ij}=0\}$. The zero classes
form a partition with positive weights across classes, so $s_i>0$.
We recall the local description in \cite[Lemma 2.1]{Chen}.
To see splitting, put $t=1/S$, $X=a_i+t^{s_i}Y$. Reduction of
$f$ modulo $t$ gives $1+c_iY$, $c_i\ne0$, hence a unique lift
with $v_i(\beta-a_i)=-s_i$ by simple-root lifting. Distinct lifts
have difference degrees $w_{ij}$. Irreducibility follows as well. A proper monic factor
would select a proper subset of the lifts. Evaluating at a center
outside that subset gives a polynomial unit since $f(a_i)=1$.
Choosing a vertex outside the subset on a positive crossing edge
gives strictly positive degree instead. At least one nonconstant
difference is essential. If all differences are constant, translation
of $X$ gives a polynomial over $\C$, which splits there.

For every nonempty proper subset $J$ of vertices let $I=J^c$ and put
\[
 w(i,J)=\sum_{j\in J}w_{ij},\quad C(J)=\sum_{i\in I}w(i,J),
\]
\[
 U_J=\prod_{j\in J}(\beta-a_j),\quad
 W(J)=mC(J)+|J|+\#\{i\in I:w(i,J)=0\}.
\]
The $U_J$ are order units. Define
$\kappa=\min_i s_i$ and $\mu=\min_i(ms_i+|E_i|)$.

\begin{theorem}\label{min}
The least $N$ of a primitive new element of $A$ is $\mu$.
Modulo $A_0^\times$ the complete list of minimizers is
\[
 T+c+bU_J,\qquad c\in\C,\quad b\in\C^\times,\quad W(J)=\mu .
\]
For singleton sets keep only one index per zero class. With this
convention there are no repetitions. The linear subspace already
gives the minimum, but can miss entire classes of minimizers.
\end{theorem}

\begin{lemma}\label{cuts}
$\min C=\kappa$ and $\min W=\mu$. The sets attaining $\mu$ are
exactly the following.
\begin{enumerate}
\item A singleton $\{i\}$ with $ms_i+|E_i|=\mu$.
\item The complement of such a singleton when $|E_i|=d-1$.
\item A transversal of two zero classes of size two when $d=4$
and these are all the classes.
\end{enumerate}
\end{lemma}
\begin{proof}
If $J\subseteq E_i$ for $i\in J$, then $C(J)=|J|s_i$ and
$W(J)=m|J|s_i+|E_i|$. For the rest of the proof assume $J$
meets two distinct zero classes, so $W(J)=mC(J)+|J|$.
Put $D=\max w_{ij}$. The relation $w_{ij}<D$ is an equivalence
relation by the ultrametric inequality.

If $I$ lies in one such class, every $k\in I$ has a $D$-edge to $J$.
For $i\in I$,
\[
 C(J)-s_i=\sum_{k\in I\setminus\{i\}}(w(k,J)-w_{ki})\ge |I|-1.
\]
Thus $W(J)\ge ms_i+d-1+(m-1)(|I|-1)$, giving only case 2
at equality. Otherwise every $k\in J$ has a $D$-edge to $I$.
For each $i\in J$,
\[
 C(J)-s_i=\sum_{k\in J\setminus\{i\}}(w(k,I)-w_{ki})\ge0 .
\]
If $|E_i|>|J|$, take $k\in J\setminus E_i$. Its summand is at least
$(|I\cap E_i|-1)w_{ki}\ge |E_i|-|J|$, giving strict inequality for
$W$ since $m\ge2$. Equality with $\mu$ therefore requires
$C(J)=s_i$ and $|E_i|=|J|$ for every $i\in J$.
All internal edges in $J$ then have weight $D$ and each vertex
there has exactly one positive edge to $I$, of weight $D$.
Each such vertex is in a different zero class, with precisely
$|I|-1$ others of its class in $I$. Hence $|E_i|=|I|=|J|$.
The $|J|$ disjoint classes of this size force
$|J|^2\le 2|J|$ and $|J|=2$. Conversely the three cases give
equality by direct substitution. The same estimates on $C$ prove
its asserted minimum.
\end{proof}

\paragraph{Reduction and interpolation.}
Let $L$ have diagonal $s_i$ and off-diagonal entries $-w_{ij}$.
The vectors of degrees of the $\beta-a_j$ are the columns of $-L$.
We include the polynomial case of the earlier small-norm
reduction for split orders. For the exchange of interpolation nodes
compare \cite[proof of Lemma 2.2]{Chen}. The translations are the
usual ones for a multigraph \cite[Section 3.1]{BN}. A reduced
graph divisor alone can still be negative at its base point.
Interpolation will rule this out for the degree vectors here.

\begin{lemma}\label{exchange}
If $H\in A_0$ has power-basis degree $1\le r<d$, there is a
set $J$ of size $r$ with $v_i(H)\ge w(i,J)$ for $i\notin J$.
Upstairs the conclusion holds with $mw$.
If $0\ne H\in A_0$ has $N_0(H)<\kappa$, it is a scalar polynomial
times a product of integral powers of the natural units.
\end{lemma}
\begin{proof}
Choose a set $F$ of size $r+1$ maximizing
$\sum_{i<j\in F} w_{ij}-\sum_{i\in F}v_i(H)$, with the first sum
over pairs in $F$. Interpolation of the leading coefficient gives
\[
 [X^r]H=\sum_{i\in F}H(\beta_i)\bigg/
                 \prod_{j\in F\setminus\{i\}}(\beta_i-\beta_j).
\]
Some $i$ satisfies $v_i(H)\ge w(i,F)$ since the left side has
nonnegative degree. Exchange $i$ for each vertex outside $F$
in the maximizing inequality. For $J=F\setminus\{i\}$ and
$k\notin F$ this gives
$v_k(H)-w(k,J)\ge v_i(H)-w(i,J)\ge0$.
The same proof works upstairs.

For the second assertion minimize negative mass
$\sum_i\max(0,-v_i)$ among translations of the vector by $L\Z^d$.
Each translation is realized by products of powers of the natural
units. No generation statement is needed at this point.
The coordinates are integral and their sum is fixed, so the
minimizing vectors form a finite set. If a minimizer has $v_q<0$,
choose one with that property minimizing $\sigma^t v$, where
$L\sigma=\mathbf1-d e_q$ (the graph is connected).
From $F=\{q\}$ adjoin any $i$ with $v_i<w(i,F)$ outside $F$.
Stopping with complement $I\ne\varnothing$ would allow the move
$v\mapsto v-L\mathbf1_I$. The coordinates in $I$ stay nonnegative
and those in $F$ only increase weakly. Either the negative mass
decreases or $v_q$ remains negative and $\sigma^tv$ drops by $|I|$.
Thus we obtain an ordering in which every prefix $F$ has
$v_i<w(i,F)$ for all $i\in F$. For the translated representative
of degree $p$, interpolation on the first $p+1$ vertices is impossible,
also for $p=0$. A nonnegative translate therefore exists.
If its representative has positive degree, exchange gives
$N_0(H)\ge C(J)\ge\kappa$. This proves the lemma.
\end{proof}

\begin{corollary}
For the split centers in this section and $\ell=d$, membership of
any $n\ge0$ in the full primitive new norm-degree spectrum is decided
by Theorem~\ref{vector} on the finitely many $b\ge0$ with $\sum b_i=n$.
\end{corollary}
\begin{proof}
The negative-mass argument of Lemma~\ref{exchange} works upstairs
with $mL$. All the natural units used there are old. This preserves
primitivity, newness and the sum. It can change the representative
degree, which is why we use the full basis here.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{min}]
For $T+c+bU_J$ the coefficient of $\beta^{|J|}$ is $b$,
so it is primitive, and the $T$-column makes it new.
The downstairs degrees of $U_J$ are $-w(i,I)$ on $J$ and
$w(i,J)$ on $I$. Thus $N=W(J)$.

Conversely let $u$ be primitive and new, with $N(u)\le\mu\le m\kappa+d-1$ and choose the
\emph{largest} nonzero column index $h>0$. Then
$mN_0(u_h)+dh\le N(u)$, so $mN_0(u_h)\le m\kappa-1$.
Lemma~\ref{exchange} makes $u_h$ a scalar polynomial times an old
unit. Divide by that unit.
Each upstairs degree is now at least $m\deg u_h+h\ge1$ with
$u_h$ denoting the new scalar column. Primitivity and newness
exclude a scalar element. Exchange upstairs gives $J$ of size
the positive representative degree $r$, and hence
\[
 N(u)\ge |J|+\sum_{i\in I}\max(1,mw(i,J))=W(J)\ge\mu .
\]
Equality forces degree one on every vertex of $J$, whence
$h=1$ and $u_1$ is constant. Rescaling gives $T+H$ for $H\in A_0$,
where $v_i(H)\le0$ on $J$ and $v_i(H)\le w(i,J)$ on $I$.
Interpolate on $J$ together with any vertex of $I$. Every term has
degree at most zero, so the leading coefficient is a constant $b$.
Then $H-bU_J$ has representative degree below $r$ and evaluation
degrees at most zero on $J$. If its degree $p$ were positive,
$J$ would contain a positive edge by Lemma~\ref{cuts}.
Select $p+1$ vertices of $J$ containing that edge. Every one sees
a positive edge in this selection, contradicting interpolation.
The remaining scalar belongs to $\C$.

Comparison of the $T$-columns forces an old unit identifying two
listed representatives to equal one. Compare the leading terms
to identify $r,b$. If the sets differ, the two monic products
differ by a nonzero constant. Substitution of a center in the second
set outside the first forces all centers of the first set to be in
one zero class. Only singletons allow this, and changing a singleton
within its class merely changes $c$. For example, for centers $0,1,S$
the expressions $T+\beta$ and $T+1+(\beta-1)$ coincide.
\end{proof}

For centers $0,1,S,S+1$, the value $2m+2$ is attained by
$T+\beta(\beta-P(T))$. If an old unit $V$ made this linear in
$\beta$, comparison of columns would make both $V$ and
$V\beta(\beta-S)$ linear. The latter has degree $\deg_X V+2$
between two and three, before any reduction modulo the quartic.
For comparison, in case 2 of Lemma~\ref{cuts} multiplication by
$\beta-a_i$ gives a linear representative since $U_J(\beta-a_i)=-1$.
This proves the last assertion of Theorem~\ref{min}. The value
of the binary minimum is already in the earlier calculations for
separated branches. Here we classify the full-basis orbits.

\begin{proposition}\label{two}
Below $m\kappa+d$ all positive columns of a primitive new element
become scalar polynomials after division by one old unit. This
threshold is sharp. For $m\ge3$ the first degree at which two
positive columns can be independent over $\C(S)$ is $\mu+d$.
\end{proposition}
\begin{proof}
Each nonzero positive column is a scalar polynomial times an old
unit by Lemma~\ref{exchange}. If the unit vectors $p,q$ of two
columns differ, applying the lemma to the units themselves gives
$p-q=Lz$ for an integral nonconstant $z$.
Summing $Lz$ on the maximum set of $z$ gives at least $\kappa$.
Thus $\sum_i\max(p_i,q_i)\ge\kappa$ and $N\ge m\kappa+d$.
Equal vectors identify the units up to constants. For $s_i=\kappa$
take $1+T(\beta-a_i+c)$, choosing
$c\notin\{a_i-a_j:j\in E_i\}$ to avoid cancellation.
This element is primitive and new, of degree $m\kappa+d$.
Its positive column has norm degree $\kappa>0$ but is primitive
over $\C[S]$, so cannot be a scalar times a unit.

For independent columns $u_j,u_k$ with $j>k>0$ put
$x=T^{j-1}u_j+T^{k-1}u_k$. Then $N(u)\ge d+N(x)$.
Dividing $x$ by its polynomial content leaves a primitive new
element, since a scalar times an old element has collinear columns.
Hence $N(x)\ge\mu$. For $ms_i+|E_i|=\mu$ take
$(T+1)(\beta-a_i)+T^2$. It is primitive by $\gcd(T+1,T^2)=1$,
has independent positive columns and degree $\mu+d$, by summing
$2$ on $E_i$ and $mw_{ij}+1$ off that class.
\end{proof}
\begin{example}[The two thresholds can differ]\label{thresholds}
Take the eleven centers $0,1,2,3,4$ and $S^4+jS$ for
$0\le j\le5$, and take any cubic $P$. The two types have
$(s_i,|E_i|)=(24,5)$ and $(25,1)$ respectively. Thus $\kappa=24$
and $\mu=76$. For $T+\beta-a_i$ the two types give $77$ and
$76$. The element $1+T(\beta+5)$ gives $m\kappa+d=83$, whereas
$1+T(\beta-1)$ gives $82$ by cancellation at the center $1$.
Finally $(T+1)(\beta-a_i)+T^2$ gives $88$ or $\mu+d=87$
according to the type. These computations use $S=P(T)$ throughout.
\end{example}

\section{The entire spectrum from finitely many tests}
Write $\mathcal N_\ell$ for the degrees of primitive new elements
using the first $\ell$ powers, in the split-center setting of
Theorem~\ref{min}.

\begin{theorem}\label{apery}
One has $\mathcal N_d+d\subseteq\mathcal N_d$ and
\[
 [m\kappa+(d-1)(d-2),\infty)\cap\Z\subseteq\mathcal N_2
 \subseteq\mathcal N_d.
\]
Thus the full spectrum is specified by the first attainable degree
in each residue class modulo $d$. All $d$ starting values are
computable by the finite vector tests above.
\end{theorem}
\begin{proof}
Multiply a primitive new element by an old unit to make its degrees
nonnegative by the reduction above. Call the result $u$.
For $c\in\C$ the degrees of $Tu+c$ are then exactly one larger
at every vertex. At least one nonscalar coordinate of $Tu$ is a
nonzero polynomial. Avoid the finitely many $c$ giving a common
zero at one of its roots. This gives primitivity. If $Tu+c$ were
old, then $Tu$ would be old, so the columns of $u$ would be
collinear over $\C(S)$ by expansion of $1/T$ in the field basis.
This contradicts the independent pair above. In particular
this step stays within any prescribed number of coordinates once
the initial vector is nonnegative.

For the second assertion fix $s_i=\kappa$. Take a polynomial $Y$
of degree $L\ge d-2$ outside $\C[P]$ and put
$X=[\beta_i(P)Y]_++Z$, where the brackets take the polynomial part
and $Z$ has degree $0\le e\le d-2$. Such $Y$ exist since adding
a multiple of $T$ allows at most one old choice. A generic $Z$
avoids cancellation at any tied root and avoids a common zero with
$Y$ at any of its finitely many zeros. The $i$th degree of $X-\beta Y$
is $e$, and every other degree is $L+mw_{ij}$. Thus
$m\kappa+(d-1)L+e$ occurs. These intervals are consecutive.
Testing from $\mu$ through $m\kappa+(d-1)(d-2)+d-1$ now suffices.
\end{proof}
This procedure uses full-basis unit reduction for each fixed $m$.
It does not give a common finite Laurent prefix for varying $m$.
The binary tail used here is a sufficient interval already present
in the earlier binary calculations.

\begin{corollary}\label{cubic}
For all cubic split-center configurations,
$\mathcal N_2=\mathcal N_3=[\mu,\infty)\cap\Z$.
\end{corollary}
\begin{proof}
Here $m\kappa+1\le\mu\le m\kappa+2$ since a zero class has
size at most two. The minimum occurs already in the binary layer
and the binary tail begins no later than $m\kappa+2$.
\end{proof}

\section{The last coordinate is redundant}

\begin{theorem}\label{last}
For all the split centers above and every $m\ge2$,
$\mathcal N_{d-1}=\mathcal N_d$. For a norm degree $n$ with
$n\le m\sum_{i<j}w_{ij}$ the highest power can be removed within
the same old-unit orbit. For larger degrees we assert only the
existence of a representative of the same norm degree.
\end{theorem}
\begin{proof}
Put $W_*=\sum_{i<j}w_{ij}$. We first consider $n\le mW_*$ in
$\mathcal N_d$. Start with a nonnegative degree vector of a primitive
new element of degree $n$, using Lemma~\ref{exchange} and its proof.
Whenever $b_i\ge ms_i$, multiply by $\beta-a_i$.
This is precisely a legal chip-firing move with $mw_{ij}$ parallel
edges between $i$ and $j$. At termination $b_i<ms_i$ for all $i$,
so interpolation on all $d$ vertices makes the coefficient of
$\beta^{d-1}$ zero.

We recall why an infinite play is impossible here. The edge count
threshold below equality is classical \cite[Theorem 2.3(c)]{BLS}.
For the last-firing argument see also \cite[proof of Theorem 3.1,
p.~8 of the preprint]{KT}. In an infinite play some
vertex fires infinitely often, hence so does every neighbor since
the number of chips is bounded. Stop after every vertex has fired
and order vertices by their last firings, latest first. Vertex $i$
has received, since its own last firing, at least
\[
 x_i=m\sum_{j<i}w_{ij}
\]
chips. Thus $n\ge\sum_i x_i=mW_*$. Equality can occur in
general chip-firing. Here it forces $b_i=x_i$ for all $i$ in
the current vector. A nonzero column $u_h$ with $h>0$ now satisfies
$v_i(u_h)<\sum_{j<i}w_{ij}$ at every vertex. If its representative
has degree $p$, interpolation on the first $p+1$ vertices would
give a leading coefficient of negative degree. This excludes all
positive columns, contrary to newness.

For $n>mW_*$ we construct representatives of power-basis degree
at most $d-2$. If all edges are positive, then
$W_*-\kappa\ge(d-1)(d-2)/2$, by removing a vertex of minimum
weighted degree. Theorem~\ref{apery} suffices. Otherwise order
the vertices so that the last two are in one zero class and the
first vertex is outside that class. Use $x_i$ as above for this
order and write
\[
 B_j=\prod_{k=1}^j(\beta-a_k),\qquad 0\le j\le d-2 .
\]
At vertex $i$ the degree of $B_j$ upstairs is
$m\sum_{k\le j}w_{ik}$ for $j<i$, and $-m\sum_{k>j}w_{ik}$
for $j\ge i$. The maximum is $x_i$, attained at $j=i-1$ for
$i<d$ and at $j=d-2$ for $i=d$ since $w_{d-1,d}=0$.
A general complex linear combination $F$ of these products realizes
$x$, by avoiding one proper hyperplane per vertex.

For $2\le e\le d$ let $G$ be a general linear combination of
$B_{d-e},\ldots,B_{d-2}$. Each of the last $e$ vertices has
a maximizing prefix among them. Thus in $F+TG$ the last $e$ degrees
rise by one. At an earlier vertex $i$ all terms of $TG$ have degree
at most one. If $x_i>0$, then $x_i\ge m$. If $x_i=0$, vertex $i$
belongs to the first zero class, so the last vertex gives a positive
edge and the terms have degree at most $1-m$.
For $e=1$ let $k$ be the length of the initial run of vertices in
the first zero class. Put $G=B_{k-1}$. Only vertex $k$ rises.
Indeed earlier vertices see the last vertex in the complementary
set. Later vertices outside the first class miss the positive edge
to $k$ in the prefix, and later vertices in that class have
$x_i\ge m$ because of vertex $k+1$.

These choices give nonnegative degrees of sum $mW_*+e$.
The $T$-column is nonzero and the top coefficient of $F$ in
degree $d-2$ can be chosen nonzero. This coefficient survives in
$F+TG$ because the two columns have different residues modulo $m$.
Adjust the constant term of $F$
by a general complex constant to avoid common roots, preserving the
degrees since only finitely many values are excluded. This supplies
$d$ consecutive values, and the operation $u\mapsto Tu+c$ in
Theorem~\ref{apery} preserves the coordinate restriction for these
nonnegative vectors. This completes the proof.
\end{proof}
For example, for the ordered centers $0,S,2S,2S+1$ the base
vector is $(0,m,2m,2m)$. The choice $G=B_1$ raises only the
second entry. A general combination of $B_1,B_2$ raises the last
three, as needed when $e=3$. A single prescribed prefix would
therefore be insufficient for this construction.
The larger-degree qualification in Theorem~\ref{last} is necessary.
For $0,1,S$ with $S=T^3$, take
$u=T+T^2\beta+\beta^2$. It is primitive and new, with vector
$(1,2,6)$ and norm degree $9>mW_*=6$. Its three columns
$\beta^2,1,\beta$ are independent over $\C(S)$. Multiplying
by any old unit preserves their rank, so no such multiple is
linear in $\beta$. Yet $1+2T^2-T^2\beta$ is primitive and new
with vector $(2,2,5)$ and the same norm degree.

\begin{example}\label{four}
Even in degree four the preceding equality need not extend one
step further. Take $0,1,2,S$ and $m=3$. Then $T+\beta(\beta-P)$
has degree eight. For a primitive new $X-\beta Y$ we have $Y\ne0$. Put $L=\deg Y$
and choose a closest branch, of error degree $e$. One has
$e+L\ge1$ by the binary determinant estimate of Section~2.
The other errors have degrees $\max(e,L+3w_{ij})$ by minimality,
including ties. For $e<0$ one has $L\ge3s_i$, since otherwise
$X=a_i(P)Y$, excluded by primitivity and newness. Hence
$N=3s_i+3L+e\ge3s_i+2L+1>8$. For $e\ge0$ a closest center $S$
already gives at least nine. At a constant center $e\ge L+3$
gives at least twelve, and otherwise $N=3+3\max(e,L)+\min(e,L)$,
which cannot be eight.
\end{example}

\section{One moving center}
Fix distinct $c_1,\ldots,c_{d-1}\in\C$ and take the centers
$c_1,\ldots,c_{d-1},S$. Call this the star family, in view of
its difference graph. Write
\[
 G(X)=\prod_{i=1}^{d-1}(X-c_i),\qquad x=\beta,\qquad S=x+1/G(x).
\]
Thus $K_0=\C(x)$ and $A_0=\C[x,1/G(x)]$. The points over infinity
are $\Omega=\{c_1,\ldots,c_{d-1},\infty\}$ on the $x$-line, each
a simple pole of $S$. Intervals below are intervals of integers.
\begin{proposition}\label{strictvectors}
In this family, for every $m\ge2$, the sets of attainable branch
vectors grow strictly at every step from two powers to $d$ powers.
\end{proposition}
\begin{proof}
For $2\le\ell<d$, the primitive new element $T+x^\ell$ has
vector $(1,\ldots,1,m\ell)$. Suppose an element with this vector
used only $1,x,\ldots,x^{\ell-1}$. Interpolate at any $\ell$
bounded branches. All differences there have degree zero and all
Lagrange coefficients have degree at most zero. Every coefficient
of the representative would have $T$-degree at most one. At the
moving branch its degree would be at most
$1+m(\ell-1)<m\ell$, a contradiction.
\end{proof}
For example, with $0,1,S$ and $S=T^2$, $T+x^2$ gives
$(1,1,4)$, while $1-(T^2+T)x$ gives $(0,2,4)$.
The branch tending to zero begins with $-1/S$. Both sums equal
six, in agreement with Corollary~\ref{cubic}.
\begin{theorem}\label{rational}
For arbitrary $m\ge2$ the full spectrum in this family is
\[
 \{ma:a\in\Z,\ a\ge d\}\ \cup\
 \bigcup_{\substack{a\ge1\\1\le t<m}}
 [\,ma+\max(1,d-a)t,\ ma+dt\,].
\]
\end{theorem}
\begin{proof}
Write $b_i=ma_i'+r_i$ with $0\le r_i<m$, let $a=\sum a_i'$,
$t=\max r_i$. Since $A_0$ is the ring of rational functions
regular off $\Omega$, the dimension of $V_h$ in the full basis is
\[
 \max(0,1+a-\#\{i:r_i<h\}).
\]
Indeed multiplying by suitable powers of the $x-c_i$ converts the
bounds into a single polynomial degree bound at infinity.
The rank condition of Theorem~\ref{vector} says $a\ge1$.
A bound at a specified point can be attained exactly when the space
for the required column is nonzero, by decreasing just that bound.
If $t=0$, the remaining condition is $\dim V_1>0$, or $a\ge d$.
If $t>0$ the strongest condition is $\#\{i:r_i<t\}\le a$.
Starting with all residues equal to $t$, one may decrease up to
$\min(a,d-1)$ of them independently by any amount from zero to $t$.
All sums in the stated interval occur, and $a$ can be distributed
among the $a_i'$ arbitrarily.
\end{proof}

\begin{example}[Why the order matters]\label{normal}
Even for the star family the set of all degree vectors in the
normalization need not be invariant under substitutions of the
same degree. Take $G(X)=X^2+X+1$. For $P=T^2+1$ we have
$T^2=x^3/G(x)$, so $T/x$ is integral over the order since its
square is $x/G(x)$. Its vector is $(1,1,-1)$, listing the
two constant centers first. This vector cannot occur in the
order. The sum of the floors upon division by two is $-1$,
so even $V_0$ is zero. For $P=T^2$ one has
\[
 T^2=(x+1)(x^2+1)/G(x).
\]
Now the order $\C[x,1/G(x),T]$ is normal, since this double
cover of the affine line with the zeros of $G$ removed has only
simple branch zeros and is smooth. The vector is therefore absent
even in the normalization. This example compares unrestricted
vectors in the two normalizations. It makes no assertion about
primitive coordinates or a change in the integer spectrum.
\end{example}

\subsection{The first block for quadratic substitution}
Now $m=2$. By Theorem~\ref{vector} we may take $S=T^2$.
Write $r=\ell-1$, so that $1\le r<d$ is the highest permitted
power of $x$. Put
\[
 I_d=[d+1,2d],\qquad
 B_r=I_d\cap\big([d+1,d+2r]\cup[2d-r,2d]\big).
\]
\begin{theorem}\label{star}
In the star family with quadratic substitution the following hold.
Representatives may have complex coefficients even when the centers
are real.
\begin{enumerate}
\item For any distinct complex constants, $B_r\subseteq\mathcal N_{r+1}$,
and $\mathcal N_{r+1}=[d+1,\infty)$ if $3r\ge d-1$.
\item For constants algebraically independent over $\Q$,
$\mathcal N_{r+1}\cap I_d=B_r$. With $r_*=\lceil(d-1)/3\rceil$,
each inclusion $\mathcal N_{r+1}\subseteq\mathcal N_{r+2}$
is strict for $1\le r<r_*$, and all layers from $r_*+1$ on coincide.
\item For arbitrary distinct real constants, the same first-block
formula holds if $d\ge5r-5$. More generally
\[
 n\in(\mathcal N_{r+1}\cap I_d)\setminus B_r
 \quad\Longrightarrow\quad n\ge 3d-6r+5 .
\]
In particular $d+2r+1$ witnesses a strict inclusion whenever
$d\ge\max(3r+2,4r-1)$.
\end{enumerate}
\end{theorem}

\begin{proof}[Constructions for Theorem~\ref{star}]
The minimum is $d+1$ by Theorem~\ref{min}. For $1\le R\le r$
take coprime $p,q\in\C[X]$ of degree $R$, with $p$ nonzero at
all constant centers and $q$ zero at exactly $t$ distinct centers,
$0\le t\le R$. The two are independent, so $p(x)+Tq(x)$ is
primitive and new. Its degrees are zero at those $t$ centers,
one at the other constant centers and $2R+1$ at infinity. This
gives every integer from $d+R$ to $d+2R$. For $1\le j\le r$,
let $J$ have size $j$ and contain the moving center.
Then $T+U_J$ gives $2d-j$, since each outside vertex has one
edge of weight one into $J$. Finally $x+T^2+T$ gives $2d$.
All vectors are nonnegative. If $3r\ge d-1$ these intervals
cover $I_d$ and the shift by $d$ gives the whole tail.
\end{proof}

\begin{lemma}\label{ratio}
Suppose $n\in(\mathcal N_{r+1}\cap I_d)\setminus B_r$.
There exist integers $D\ge1$, $0\le t\le D$, $C\ge0$ and a
nonzero $H\in\C[S,X]$ of $X$-degree $k\le r-D$ such that
\[
 n=d+2D+2C-t,\qquad C>k,\qquad C\le (d-r-1-D)/2 .
\]
Here $C$ counts the zeros with multiplicity of
$H(x+1/G(x),x)$ off $\Omega$.
\end{lemma}
\begin{proof}
Write the candidate as $A(S,x)+TB(S,x)$, both columns of
$X$-degree at most $r$. They are independent over $\C(S)$.
Their ratio on the $x$-line is a nonconstant reduced fraction
$p(x)/q(x)$ of degree $D=\max(\deg p,\deg q)$. Let $C$ initially
count their common zeros off $\Omega$ with minimum multiplicity.
If $a_i',b_i'$ are the pole orders of $A,B$ at the points of
$\Omega$ (allowed to be negative), then
\[
 \sum_i\max(a_i',b_i')=D+C .
\]
Indeed write the two rational functions as $hp,hq$. Off $\Omega$
the multiplier $h$ has no poles and its zeros contribute $C$.
On $\Omega$ the maximum for $p,q$ contributes only $D$ at infinity.
Let $t$ count the distinct poles of $p/q$ on $\Omega$.
The degree at a branch is $\max(2a_i',2b_i'+1)$, which proves the
formula for $n$, since precisely the $t$ points with $a_i'>b_i'$
lose one from $2\max(a_i',b_i')+1$. Since $n<2d-r$ and $t\le D$,
we obtain $D+2C\le d-r-1$. Therefore $Aq-Bp$ has $X$-degree
at most $r+D<d$.
It vanishes at $x$ and is identically zero in $\C[S,X]$.
Coprimality gives $A=Hp$, $B=Hq$ in this polynomial ring,
and $k\le r-D$. Finally $n>d+2r$ gives $C>r-D\ge k$.
\end{proof}

\begin{lemma}\label{count}
With $H,C,k$ as in Lemma~\ref{ratio} one has
\[
 \operatorname{trdeg}_{\Q}\Q(c_1,\ldots,c_{d-1})\le C+k+1 .
\]
For distinct real constants one also has $d-1\le C+3k$.
\end{lemma}
\begin{proof}
Put $L=\deg_S H$, $B(X)=[S^L]H(S,X)$. Form the polynomial
\[
 J(X)=G(X)^L H(X+1/G(X),X)
     =h(X)\prod_{i\in E}(X-c_i)^{z_i},
\]
where $E$ is the support of its zeros among the centers,
$z_i>0$, and $h$ has degree $C$. At all the constant centers
$J(c_i)=B(c_i)$ by expansion in $S$. Thus for $b=|E|$,
$U=\prod_{i\in E}(X-c_i)$ divides $B$, and $b\le k$. Put
$Q=\prod_{i\in E}(X-c_i)^{z_i-1}$, $B_1=B/U$.
At the remaining $d-1-b$ centers we have
\[
 h Q=B_1,\qquad \deg B_1\le k-b
\]
as a relation of values. It is not a polynomial identity since
$C>k$. Scale both sides so that $h$ is monic. The remaining
centers are algebraic over a field generated by the $b$ centers
in $E$, the $C$ lower coefficients of $h$ and at most $k-b+1$
coefficients of $B_1$. This proves the first bound.

Suppose now that the centers are real. Take real parts after the
scaling, keeping the same notation for $h,B_1$. The leading
coefficient of $h$ remains one and $Q$ is real. If $B_1$ is zero,
then $d-1-b\le C$ and we are done. Otherwise discard the $a$
remaining centers where $B_1$ vanishes, dividing $h$ and $B_1$
by the corresponding common linear factors. Denote the new
polynomials by $u,v$, of degrees $C-a$ and at most $k-b-a$.
At $M=d-1-b-a$ ordered points the rational function $uQ/v$ is one.
Its derivative has numerator
\[
 Q(u'v-uv')+Q'uv .
\]
It is nonzero by the degree inequality. Away from $E$ it has at
most $C-a+k-b-a+b-1$ distinct zeros, since each root of $Q$ of
multiplicity $z$ contributes a factor of multiplicity at least
$z-1$ to this numerator. Of the $M-1$ intervening intervals,
at most $k-b-a$ contain a zero of $v$, and at most $b$ contain
a point in $E$. On every other interval Rolle's theorem gives
a distinct derivative zero outside $E$. Consequently
\[
 M-1\le (k-b-a)+b+(C+k-2a-1),
 \qquad d-1\le C+2k+b-2a\le C+3k .
\]
One must allow for intervals meeting $E$. A derivative zero
forced between equal values can be at an excluded point, as for
$X^2$ on $[-1,1]$ with $0$ excluded.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{star}]
An extra value requires $d\ge3r+2$. By Lemma~\ref{ratio},
$C+k+1\le (d+r-2)/2<d-1$. This proves the assertion under
algebraic independence, and in fact whenever the transcendence
degree exceeds $(d+r-2)/2$. For real centers Lemma~\ref{count} gives
\[
 n\ge d+D+2(d-1-3r+3D)\ge3d-6r+5 .
\]
This contradicts $n<2d-r$ if $d\ge5r-5$. If $d\ge3r+2$ then
$d+2r+1$ lies in the proposed gap and belongs to $B_{r+1}$.
For $d\ge4r-1$ the real lower bound excludes that value in the
preceding layer. These observations give the claimed inclusions.
\end{proof}

\begin{corollary}\label{long}
For each $k\ge1$ take $d=\max(3k+2,4k-1)$, constant centers
$0,1,\ldots,d-2$, and the moving center $S$. For every quadratic
substitution the first $k$ inclusions
$\mathcal N_2\subsetneq\cdots\subsetneq\mathcal N_{k+2}$ are strict.
\end{corollary}
\begin{proof}
Apply part 3 for $r=1,\ldots,k$. For $P=T^2$ the witness
$x^{r+1}+T$ has degree one at each constant center and $2r+2$
at the moving center, giving exactly $d+2r+1$.
\end{proof}

\subsection{Exceptional real configurations}
\begin{proposition}\label{exceptional}
The bound $3d-6r+5$ for additional degrees is attained for every
even $r\ge4$ at $d=5r-6$. At $d=4r-2$ for the same $r$, the
integer $d+2r+1$ can already occur in $\mathcal N_{r+1}$.
In particular for $d=14$ the first layer equal to the full
spectrum can depend on the constants.
\end{proposition}
\begin{proof}
For the two assertions respectively choose
\[
 (d,C)=(5r-6,2r-4)\quad\text{or}\quad (4r-2,r).
\]
Put $k=r-1$ and
\[
 U(X)=\prod_{j=1}^k(X-4j),\qquad
 h(X)=\prod_{j=1}^{C}(X+4j),\qquad
 W(X)=U(X)^2(X-4)^r .
\]
Then $hW-1$ is monic of degree $d$ and has at least $C+2k=d-r$
distinct real roots. Indeed it is negative at the displayed
roots of $hW$. On at least one side of every negative simple
root, and on both sides of each positive root, its value at
distance two is positive, since the sign of $hW$ there is positive
and each factor has absolute value at least two. The resulting
open intervals are disjoint.

Let $V$ be the monic polynomial on any $d-r$ of these distinct
roots and put $A=(hW-1)/V$. Take the $d-1$ roots of $G=UV$
as the constant centers. The polynomial
\[
 H(S,X)=(S-X)U(X)+A(X)
\]
has $X$-degree $r-1$, since $A$ is monic of degree $r$ and the
next coefficient involves $S$. At $x$ it equals $hW/V$, giving
exactly $C$ zeros off $\Omega$. Now $(x+T)H(S,x)$ has degree
$r$ in $x$ and is new. It is primitive since $H(S,4)=A(4)\ne0$
and $X+T$ is monic. Its norm degree is $d+1+2C$, as $x+T$
has degree $d+1$ and the old factor contributes $2C$. This gives
the asserted values, strictly between $d+2r$ and $2d-r$.

At $(d,r)=(14,4)$ the extra value is $23$, the sole missing
integer in $B_4$. To obtain all degrees $23+jd$ for $j\ge0$,
first apply the shift operation repeatedly to $x+T$, which has
nonnegative degrees, and only then multiply by $H$. Each shifted
factor has $X$-degree one. The product has $X$-degree $r<d$, so no reduction modulo
$f$ is needed. It is primitive by Gauss's lemma, and multiplication by the nonzero old factor cannot turn
a new element into an old one, by comparison of columns.
Thus $\mathcal N_5=[15,\infty)$ in this configuration, whereas
$\mathcal N_4$ still misses $21$ by Theorem~\ref{star}. For
algebraically independent constants $\mathcal N_5$ misses $23$
and $\mathcal N_6$ is the first full layer. The center difference
degrees are identical in the two examples.
\end{proof}
The order of the operations matters here. For $d=14$ the old
factor $H=hW/V$ has downstairs degree $-6$ at $4$, degree $-2$
at the other two roots of $U$, degree one at each of the ten
chosen roots of $V$ and degree four at infinity. Thus $(x+T)H$
has vector
\[
 (-11,-3,-3,\underbrace{3,\ldots,3}_{10},10).
\]
Adding a nonzero constant to $T(x+T)H$ replaces all three negative
entries after the shift by zeros and gives degree $51$.
Shifting the linear factor first gives degree $37$, as required.

\paragraph{Use of AI tools.}
The manuscript was primarily generated and prepared with AI assistance. Independent human verification of the mathematical arguments is not claimed.

\end{document}